\documentclass[11pt]{article}
\usepackage[a4paper,margin=29mm,top=27mm,bottom=27mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Cofactor projections for correlations of primes with almost primes},
 pdfauthor={yong Li},
 pdfsubject={Number Theory (math.NT); MSC 2020: 11N36, 11P32},
 pdfkeywords={sieve methods, almost primes, Vaughan's identity, mean square estimates, Goldbach-type problems}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newenvironment{proof}[1][Proof]{\par\smallskip\noindent\textit{#1.}\ }{\unskip\nobreak\hfill$\square$\par\medskip}
\newcommand{\one}{\mathbf{1}}
\newcommand{\VV}{\mathcal V}
\newcommand{\SSS}{\mathfrak S}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\RR}{\mathcal R}
\newcommand{\e}{\varepsilon}
\newcommand{\ph}{\varphi}
\newcommand{\dx}{\,\mathrm{d}}
\newcommand{\lv}[1]{\log_N #1}
\newcommand{\norm}[1]{\left\|#1\right\|}
\title{\bfseries Cofactor projections for correlations\\ of primes with almost primes}
\author{yong Li}
\date{\small 14 December 2026}

\begin{document}
\maketitle
\vspace{-1.1em}
\begin{abstract}
For a fixed even target $N$ we study the discrepancy in a weighted
count of representations of $N$ as a prime plus a product of two
or three primes. Applying a weighted Vaughan identity to the prime
weight introduces products $rs$, with $s>N^v$, and gives a vector
of centered correlations indexed by $r$.
A discrepancy forces a lower bound on the harmonic sum of squared
entries over $N^a<r\le N^{1/2+b}$, where $0<a<b<1/2-v$.
For a specified family of weighted Vaughan tests we determine the
best coefficient of the squared discrepancy obtainable by linear
combination and Cauchy--Schwarz. It is $\log(1+2(b-a))$ for a common
upper cutoff and $2(b-a)$ when the cutoff can vary with the test.
On the longer range ending at $N^{1-v}$, interchanging two prime
factors improves the latter limiting bound when $0<a<v<1/4$.
These are necessary conditions for a large discrepancy; we do not
obtain a small upper bound on the sum of squares.
\end{abstract}

\section{The question and the bounds}

Suppose one even integer $N$ is fixed. If the weighted count of ways of writing
$N$ as a prime plus a prescribed almost prime deviates substantially
from its main term, where must that deviation be visible? We show that
it forces a mean-square deviation among a family of other correlations,
none of which uses the cofactor $r=1$. The point of varying the cutoff
in a divisor identity is that the \emph{same} discrepancy must be
reproduced by many asymptotically orthogonal tests.

Write $L=\log N$, $w(n)=\one_{\{n\ {\rm prime}\}}\log n$ and let $\Lambda$
denote the von Mangoldt function, including prime powers. Our normalization is
\[
 \SSS=\SSS(N)=2\prod_{p>2}\left(1-\frac{1}{(p-1)^2}\right)
                 \prod_{\substack{p\mid N\\p>2}}\frac{p-1}{p-2}.
\]
Products indexed by $p$ are over primes. In particular $\SSS\gg1$;
we do not assume an absolute upper bound.

Fix $0<t<1/3$. For $j=2,3$ and a fixed real Lipschitz function $f$ on
$[0,1]$ vanishing on $[0,t]$, put
\[
 B_{j,f}(n)=\log n\prod_{k=1}^j f(\lv{p_k})
 \quad\text{if }1<n<N,\quad n=p_1\cdots p_j,
\]
and put it equal to zero otherwise. Prime factors are counted with
multiplicity; the integer is counted once, not once per ordering.
Allow $B$ to be any fixed finite real linear combination of these
weights. Define $h(B)$ by linearity from
\[
 h(B_{j,f})=\frac{1}{j!}\int_{\substack{x_1,\ldots,x_j\ge t\\
                     x_j=1-x_1-\cdots-x_{j-1}}}
 \prod_{k=1}^j\frac{f(x_k)}{x_k}\dx x_1\cdots\dx x_{j-1}.
\]
For example, take $t=2/13$ and $B=B_{2,f}-B_{2,g}+B_{3,f}$, where $f,g$ rise linearly
from zero to one on $[2/13,5/32]$ and $[0.49,0.495]$, respectively,
and are constant elsewhere. This removes the most balanced two-factor products.
Our quantity of interest is
\begin{equation}\label{E}
 E=E_N(B)=\frac{1}{N\SSS}\sum_{1<n<N} B(n)w(N-n)-h(B).
\end{equation}

Fix $0<v<1/2$, $U=N^v$ and $X=N^{1-v}$. For $1\le r\le X$ define
\begin{align}
 Y(r)&=\frac{r}{N\SSS}\sum_{U<s<N/r}\Lambda(s)B(N-rs),\label{Y}\\
 W(r)&=\one_{(r,N)=1}\prod_{\substack{p\mid r\\p>2}}\frac{p-1}{p-2},
 \notag\\
 b_*(r)&=\frac{W(r)}{N}\sum_{1<n<N-rU} B(n),\qquad Z(r)=Y(r)-b_*(r).\label{W}
\end{align}
Write $D(r)$ for the product in $W(r)$ without the coprimality condition.
The reference value $b_*$ uses only the almost-prime weight; it is not
an assertion of an asymptotic formula for any individual row.
Set
\[
 \VV(\alpha,\beta)=\sum_{N^\alpha<r\le N^\beta}\frac{|Z(r)|^2}{r}.
\]
In particular there is no further division by $L$.

\begin{theorem}[Localization]\label{thm:local}
For fixed $0<a<b<1/2-v$, as $N$ tends to infinity through the even integers,
\begin{equation}\label{loc}
 \VV(a,1/2+b)\ \ge\ 2(b-a)\,|E|^2-o(1).
\end{equation}
On the full range one also has
$\VV(a,1-v)\ge (1-2v-2a)|E|^2-o(1)$ for $0<a<1/2-v$.
\end{theorem}

The coefficient in \eqref{loc} has a restricted optimality property.
If all the tests in Section~\ref{sec:gram} are stopped at the same
upper limit $N^{1/2+b}$, the best coefficient in that family is
$\log(1+2(b-a))$. Allowing shorter ranges for some tests gives
$2(b-a)$; see Proposition~\ref{prop:windows}. A different kind of test
gives a further gain on the full range.

\begin{theorem}[Prime interchange]\label{thm:exchange}
For fixed $0<a<v<1/4$, put $\Delta=v-a$, $j_0=1/2-2v$ and
\[
 K_0=2(\Delta+j_0)=1-2v-2a,\qquad
 R=4\bigl(\Delta^2j_0+\Delta^3/3\bigr).
\]
Then, as $N$ tends to infinity through the even integers,
\begin{equation}\label{better}
 \VV(a,1-v)\ \ge\ K_{\rm split}|E|^2-o(1),\qquad
 K_{\rm split}=2j_0+\frac{(2\Delta)^2}{2\Delta-R}.
\end{equation}
In particular $K_{\rm split}>K_0$. No optimality is asserted for
the enlarged family that includes prime interchange.
\end{theorem}

For example, let $v=2/25$ and $a=1/25$. At $b=4/25$,
\eqref{loc} gives $\VV(0.04,0.66)\ge (6/25)|E|^2-o(1)$.
On the longer range, \eqref{better} gives
\[
 \VV(0.04,0.92)\ \ge\ \frac{17362}{22775}|E|^2-o(1).
\]
Here $b$ approaches $0.42$ from below; we never need a distribution
estimate at the endpoint.

\paragraph{Context.}
The divisor weights used here are classical. For $r>1$, the coefficient
$c_I(r)$ in Section~\ref{sec:common} is the negative of a Barban--Vehov divisor sum;
see Graham~\cite{Graham} and Murty~\cite[Section~1]{Murty}.
Sedunova~\cite[Lemmas 1.5--1.6 and Corollary 1.7]{Sed} uses the
weighted Vaughan identity, the mixed moment and the logarithmic cutoff
in a mean-value problem. For a related bilinear form in sieve profiles
see Carneiro et al.~\cite[Theorem 1.2]{CCHM}.
Our distribution argument follows the convolution principle exemplified
by Motohashi~\cite{Moto}.

The use of bilinear information to detect primes has a substantial
literature; see, for example, Friedlander and Iwaniec~\cite{FI} and
Ford and Maynard~\cite{FM}. Our question goes in a different direction:
what lower bound on a particular quadratic sum is forced by a given
discrepancy? For conditional results on divisors and factorizations
of $N-p$ see Aquila~\cite{Aquila}.

Two points of comparison occur in a preprint of Pouly~\cite{Pouly}.
Theorems 1.1 and 1.2 there study averages over Vaughan cutoffs for a
Liouville correlation. Separately, Proposition A.1 bounds the square
of a harmonic average by a mean square of the difference between
two conditional averages, one over primes and one over semiprimes,
at a common cofactor. In our tests the target $N$ is fixed, each row contains
a single von Mangoldt sum with an explicit reference value, and the
cofactor $1$ is excluded. The feature used in Theorem~\ref{thm:local}
is that tests of the same discrepancy can be stopped at different
cofactor limits depending on their individual cutoff intervals.

Switching between variables is standard in sieve problems; see, for
example, Matom\"aki and Zuniga--Alterman~\cite{MZ}. In
Theorem~\ref{thm:exchange} we exchange the prime factors of $rs$ to
construct a test with asymptotically zero pairing with the centered
rows. Its pairing with the localized tests is determined by a
difference of two interval lengths. Neither theorem gives an upper
bound tending to zero for $|E|$ or proves that $N$ is a sum of two primes.

\section{Distribution and a row bound}\label{sec:inputs}

All implied constants may depend on fixed weights and real parameters.
We write $\RR$ for a quantity $O_A(L^{-A})$ for every fixed $A>0$.
The value can change between occurrences. Endpoints in sums over
positive integers are literal; either side of a jump can be obtained
by a one-sided limit.

\begin{lemma}\label{input}
Uniformly for $0\le y\le N$, writing $P_B(y)=\sum_{1<n<y}B(n)$
for the prefix sum, one has
\begin{equation}\label{mass}
 P_B(y)=y h(B)+O(N/L),\qquad \sum_{n<N}|B(n)|\ll N .
\end{equation}
For every $A>0$ there exists $C=C(A)$ such that, for $Q=\sqrt N L^{-C}$,
\begin{equation}\label{dist}
 \sum_{q\le Q}\max_{0\le y\le N}
 \left|\sum_{\substack{1<n<y\\n\equiv N\bmod q}}B(n)
 -\frac{\one_{(q,N)=1}}{\ph(q)}P_B(y)\right|\ll_A NL^{-A}.
\end{equation}
\end{lemma}

\begin{proof}
Work with one $B_{j,f}$. Mark one prime $p$ in $n=mp$, putting
$\beta_p=f(\lv p)\log p$ and
$\alpha_m=\one_{\Omega(m)=j-1}\prod_{\ell\mid m,\ \ell\ {\rm prime}}
 f(\lv\ell)^{\mathrm{ord}_\ell(m)}$. The sum over the marked prime
gives the desired weight except for repetitions. A repeated prime
factor above $N^t$ occurs in $O(N^{1-t})$ integers. All nonzero
coefficients have prime factors exceeding $N^t$.

The mass formula is immediate for $y=0$. For $y>0$ sum over
\emph{all} $1\le m\le N$ and extend $f$ by zero below $t$.
For $z=y/m$ the prime number theorem and partial summation give
$\sum_{p<z}\beta_p=z f(\lv z)+O_f(z/L)$ if $z\ge N^t$.
Indeed the error in freezing $f$ in the integral is bounded using
$\int_0^z\log(z/u)\dx u=z$. For $z<N^t$ both the prime sum and
$z f(\lv z)$ vanish. Replacing $\lv z$ by $\log_N(N/m)$ over
the entire outer sum costs
$O(N/L)$ since $y|\log(y/N)|\ll N$ and
$\sum_{\alpha_m\ne0,\,m\le N}1/m\ll1$.
Expand the remaining $j-1$ primes in ordered tuples and divide by
$(j-1)!$; the repeated-prime harmonic mass is $O(N^{-t})$.
On $[t,1]$ the measure $\sum_p p^{-1}\delta_{\log_N p}$ has interval
masses given by $\dx x/x$ with error $O_t(1/L)$, by partial
summation. Applying this in each variable against functions of
uniformly bounded variation gives the simplex integral with the
extra factor $jx_j$. Its integral is unchanged on removing this
factor by symmetry and $\sum x_i=1$. The same argument with
absolute values proves the second assertion of \eqref{mass}.

We give distribution details since the cutoff $y$ will depend on
the modulus. Repeated-prime errors in the progressions cost
$N^{1-t+o(1)}$ in total: each exceptional $n$ occurs for at most
$\tau(N-n)$ moduli. The same bound covers nonunit moduli, since
then a prime $p>N^t$ divides both $n$ and $N$. In the principal
character term for a unit modulus we may restore nonunits $n$:
each $p\mid n$ costs at most
$\sum_{q\le Q,\,p\mid q}1/\ph(q)\ll L/(p-1)$.
Here $\sum_{k\le N}1/\ph(k)\ll L$ follows by expanding $k/\ph(k)$.

For the other characters write $q=hk$ with primitive conductor $h>1$.
In the induced sum impose $(m,k)=(p,k)=1$, and bound
$1/\ph(hk)$ by $1/(\ph(h)\ph(k))$. No coprimality of $h,k$ is required.
For $h\le L^D$ with $D$ fixed, we have $h\le(\log x)^{D+1}$
throughout $x\ge N^t$ for large $N$. Sum the Siegel--Walfisz
estimate \cite[Lemma 2]{SW} over reduced classes against a
nonprincipal primitive $\chi$ modulo $h$. Its main terms cancel;
the loss of at most $\ph(h)$ is absorbed by the exponential saving.
Partial summation against $f(\lv x)\log x$ thus gives, for any fixed $J$,
\[
 \max_{0<y\le N}\left|\sum_{\substack{p<y/m\\(p,k)=1}}\beta_p\chi(p)\right|
 \ll_{D,J} (N/m)L^{-J}+L,
\]
where $\sum_{p\mid k}\log p\le\log k$ accounts for deleted primes.
Only $m\le N^{1-t}$ contribute. Using $\sum_m|\alpha_m|/m\ll1$
on this range and at most $\ph(h)$ characters per conductor, the
total is $\ll L^{D+1}(NL^{-J}+N^{1-t}L)$. Take $J>A+D+2$.

For the remaining $h\asymp H\gg L^D$, split the variables into dyadic intervals
$m\asymp M$, $p\asymp P$, with $MP\le N$ for their lower endpoints.
Separate the moving boundary $mp<y$ by replacing $y$ with the
half-integer $y'$ selecting the same products. For $y>1$, use
\[
 \one_{mp<y}=\frac12+\frac1\pi\int_0^{N^5}
       \frac{\sin(u\log(y'/(mp)))}{u}\dx u+O(N^{-4}).
\]
The logarithmic distance is $\gg1/N$; integration by parts bounds
the tail. The range below $N^{-2}$ contributes $O(LN^{-2})$
per pair. Both errors are negligible even on summing trivially
over $q\le Q$. On the rest, taking absolute values removes the
phase involving $y'$ and costs $O(L)$ in integration. For each
$k$ the twisted variable sums are bounded by Cauchy--Schwarz and
the multiplicative large sieve \cite[Theorem 2]{Harcos}, which
give, before multiplication by $1/\ph(k)$,
\[
 \ll \frac{L^2}{H}\sqrt{MP(M+H^2)(P+H^2)}
 \ll L^2\big(N/H+N^{1-t/2}+Q\sqrt N\big).
\]
Indeed the sieve weight is $h/\ph(h)$ and the two squared
coefficient norms are $O(M)$ and $O(PL^2)$. In nonempty boxes
$M,P\gg N^t$, hence $M+P\ll N^{1-t}$. The three dyadic
splittings and $\sum_{k\le Q}1/\ph(k)$ lose only fixed powers
of $L$. Taking $D,C$ large in terms of $A$ proves \eqref{dist}.
\end{proof}

\begin{lemma}[Row capacity]\label{cap}
For $1\le R_1<R_2\le X$,
\begin{equation}\label{shell}
 \sum_{R_1<r\le R_2}\frac{Y(r)^2+Z(r)^2}{r}
       \ll_{v,t,B}1+\log(R_2/R_1).
\end{equation}
Also $E=O(1)$. The bounds hold with $|B|$ in place of $B$ in the row sum.
\end{lemma}

\begin{proof}
If $(r,N)>1$ and the row is not zero, some $p>N^t$ divides
$r,N$. Such rows have total harmonic mass $O_t(LN^{-t})$, so
the bound $Y(r)\ll L^2$ suffices. For unit rows put $H=N/r\ge N^v$.
Prime powers of exponent at least two contribute $O(L^3/\sqrt H)$
to $Y(r)$. We claim that $|Y(r)|\ll D(r)$, even with $|B|$.

Here are details of the elementary upper sieve for this claim.
Let $z=H^\delta$, $\delta=\min(t/2,1/80)$, and $D_0=H^{1/10}$.
Having removed higher prime powers, we need count only primes $s$.
Those with $s\le z$ contribute $O(L^2 z/H)$. For the rest,
$s>z$ is prime and every prime factor of $N-rs$ exceeds $N^t\ge z$
when $B(N-rs)\ne0$. Thus $s$ avoids the roots of $s(N-rs)$ modulo
every $p\le z$. The number of forbidden classes is $\nu(p)=1$ for
$p\mid rN$ and $2$ otherwise. On squarefree products of these
primes extend $\nu$, $\alpha(p)=\nu(p)/p$ and
$g(p)=\alpha(p)/(1-\alpha(p))$ multiplicatively.
Let $G=\sum_{d\le D_0}g(d)$ on this support.
Choose $z_l=\mu(l)g(l)/G$ and
$\lambda_d\alpha(d)=\sum_{d\mid l,\,l\le D_0}\mu(l/d)z_l$,
on the same support. Then $\lambda_1=1$ and
$|\lambda_d|\le 3^{\omega(d)}$. Squaring the sum of $\lambda_d$
over $d\mid s(N-rs)$ bounds the sifted count from above by
\[
 H\sum_{d,e}\lambda_d\lambda_e\alpha([d,e])
   +O\left(\left(\sum_{d\le D_0}6^{\omega(d)}\right)^2\right)
 = H/G+O(D_0^2L^{12}).
\]
Here $[d,e]$ denotes the least common multiple. The main form
diagonalizes to $\sum_l z_l^2/g(l)$ by
$1/\alpha((d,e))=\sum_{l\mid(d,e)}1/g(l)$; the error uses
the Chinese remainder theorem and $6^{\omega(d)}\le\tau_6(d)$,
the ordered six-fold divisor function.

Under the unrestricted product weights proportional to $g(d)$,
the probability that $p\mid d$ is $\alpha(p)$.
Thus the mean of $\log d$ is at most $2\log z+O(1)$, so at
least half the mass lies below $D_0$ for large $N$. Comparing
local factors gives
\[
 G\gg\prod_{p\le z}(1-\nu(p)/p)^{-1}
   \gg \frac{(\log z)^2}{\SSS D(r)}.
\]
Indeed the ratio of $1-\nu(p)/p$ to $(1-1/p)^2$ is
$1-(p-1)^{-2}$ at ordinary odd primes, with an extra factor
$(p-1)/(p-2)$ at odd primes dividing $rN$, and is $2$ at $2$.
This proves the claim on multiplying the count by $O(L^2/(H\SSS))$.

Since $D^2=\mathbf1*g_2$ with $g_2$ nonnegative, supported on
squarefree integers and $g_2(p)=O(1/p)$, one has
$\sum_d g_2(d)/d\ll1$. Summing over multiples of $d$ proves
\eqref{shell}, using $|b_*|\ll W$ by \eqref{mass}.
At $r=1$, $Y(1)$ differs from the first term of \eqref{E} by
$O(L^3(N^{-1/2}+U/N))$. This proves boundedness of $E$.
\end{proof}

\section{A common vector for all cutoffs}\label{sec:common}

For an interval $I=[u,w_0]$ of positive length inside $(0,1/2-v)$ put
\[
 \eta_I(d)=\frac{1}{|I|}\int_I\one_{d\le N^x}\dx x,\quad
 \mu_I(d)=\mu(d)\eta_I(d),\quad c_I=(\mu-\mu_I)*\mathbf1.
\]
The star denotes Dirichlet convolution and $\mathbf1$ is the
constant function. We have $c_I(r)=0$ for $r\le N^u$, including
$r=1$. Only for $r>1$ do we use $c_I(r)=-\sum_{d\mid r}\mu_I(d)$.
Throughout the rest of the paper put
$\ip{f}{g}=\sum_{1<r\le X}f(r)g(r)/r$, $\norm{f}^2=\ip{f}{f}$.

\begin{lemma}[Local coefficients]\label{mob}
For each fixed $\delta>0$, uniformly for $N^\delta\le z\le N$,
\begin{align}
 \sum_{\substack{d\le z\\(d,N)=1}}\frac{\mu(d)}{\ph(d)}
  &=\RR,\qquad
 -\sum_{\substack{d\le z\\(d,N)=1}}\frac{\mu(d)\log d}{\ph(d)}
  =\SSS+\RR,\label{coef}\\
 \ph(s)\sum_{(d,N)=1}\frac{\mu_I(d)}{\ph(ds)}
  &=\RR\quad (s=p^k\le N,\ (s,N)=1).\label{overlap}
\end{align}
\end{lemma}

\begin{proof}
In \eqref{coef} we may replace $N$ in the coprimality condition
by any even $M\le N^2$, with main term $\SSS(M)$.
For $\Re z'>0$ the Dirichlet series for $\mu(d)\one_{(d,M)=1}/\ph(d)$
is $\zeta(1+z')^{-1}J_M(z')$, with local factors of $J_M$ given by
\[
 \frac{1-\one_{p\nmid M}p^{-z'}/(p-1)}{1-p^{-1-z'}}.
\]
Hence $J_M(0)=\SSS(M)$. If $j_M(l)$ are its coefficients and
$\sigma=1/\log L$, then $\sum_l |j_M(l)|l^\sigma\ll L^{O(1)}$.
For $p\nmid M$ the absolute local excess is $O(p^{-2+\sigma})$;
for $p\mid M$ sum $O(p^{-1+\sigma})$, splitting at $L^2$ and
using $\omega(M)\ll L$ above the split. This gives the stated
polynomial bound in $L$, also with one logarithm after halving
$\sigma$.

The classical Mertens function bound, for example
\cite[Theorem 1.1, (9)]{ML}, by partial summation gives
$\sum_{m\le y}\mu(m)/m=\RR$ and
$-\sum_{m\le y}\mu(m)\log m/m=1+\RR$ for $y\ge N^{\delta/2}$.
The constants follow from $1/\zeta(1+z')=z'+O(z'^2)$ at zero.
Convolve with $j_M$: for $l\le\sqrt z$ use those two estimates,
and for $l>\sqrt z$ use the absolute moment bound and the trivial
$O(L^2)$ bound for the inner sums. This proves \eqref{coef}.
Averaging over the cutoff proves the same assertions for $\mu_I$.

For \eqref{overlap}, separate $p\mid d$ to obtain exactly
\[
 \sum_{(d,Np)=1}\frac{\mu_I(d)}{\ph(d)}
 -\frac1p\sum_{(m,Np)=1}\frac{\mu(m)\eta_I(pm)}{\ph(m)}.
\]
For $p\le N^{u/2}$ use the preceding estimates also at the
shifted cutoff; for larger $p$ bound the second term by $O(L/p)$.
\end{proof}

\begin{lemma}[Transfer]\label{trans}
For each fixed $I=[u,w_0]\subset(0,1/2-v)$ we have
\[
 \ip{c_I}{Y}=E+O(1/L), \qquad
 \sum_{1<r\le R}\frac{c_I(r)Z(r)}r=E+O(1/L)
\]
for $N^{1/2+w_0}L^C\le R\le X$ with a sufficiently large fixed $C$.
\end{lemma}

\begin{proof}
Write $\Lambda_{\le U}$ and $\Lambda_{>U}$ for the two restrictions
of $\Lambda$. Since $\Lambda*\mathbf1=\log$ and
$\mu*\mathbf1=\one_{\{1\}}$, we have
\begin{equation}\label{vaughan}
 \Lambda=\Lambda_{\le U}+\mu_I*\log
  -\mu_I*\mathbf1*\Lambda_{\le U}+c_I*\Lambda_{>U}.
\end{equation}
This weighted Vaughan identity is applied at $i=N-n>0$ and
summed against $B(n)/(N\SSS)$. The first term costs
$O(UL^2/N)$. In the second, use \eqref{dist} for $d\mid i$
and partial summation against $\log(N-n)$.
The principal contribution before normalization is
\[
 \sum_n B(n)\log(N-n)\sum_{(d,N)=1}\frac{\mu_I(d)}{\ph(d)}
 -\sum_n B(n)\sum_{(d,N)=1}\frac{\mu_I(d)\log d}{\ph(d)}
 =\SSS\sum_n B(n)+N\RR .
\]
The minus sign here is essential. In the third term the modulus is
$ds$, not the least common multiple, with $s\le U$.
Since $ds\le N^{w_0+v}$, \eqref{dist} applies. The total absolute
coefficient at $q=ds$ is at most $\sum_{s\mid q}\Lambda(s)=\log q$.
The main term is negligible by \eqref{overlap} and
$\sum_{s\le N}\Lambda(s)/\ph(s)\ll L^2$.
The last term of \eqref{vaughan} gives $\ip{c_I}{Y}$.
Replacing $\Lambda$ by $w$ on the left costs $O(N^{-1/2}L^3)$.
Equation \eqref{mass} proves the first assertion.

For $R>1$ the omitted tail is exactly
\[
 -\frac{1}{N\SSS}\sum_{U<s<N/R}\Lambda(s)
 \sum_{d\le N^{w_0}}\mu_I(d)
 \sum_{\substack{1<n<N-Rs\\ n\equiv N\bmod ds}} B(n).
\]
In the asserted range $ds\le\sqrt N L^{-C}$. Apply \eqref{dist},
choosing $C$ for a fixed saving greater than $L^{-3}$.
The prefix depends on $s$ but not on $d$, so \eqref{overlap}
again disposes of the main term. This bounds the tail by $O(L^{-2})$.

It remains to justify centering. For $R\le X$, $(d,N)=1$ and
$R/d\ge N^\delta$ one has
\begin{equation}\label{centercoef}
 \sum_{\substack{r\le R\\d\mid r}}\frac{W(r)}r
 =\frac{\log(R/d)+C_N+\sum_{p\mid d}\log p/(p-1)^2}
        {\SSS\ph(d)}
    +\frac{D(d)}{d}\RR ,
\end{equation}
where $C_N=\gamma+\sum_{p\mid N}\log p/(p-1)
-\sum_{p\nmid N}\log p/(p-1)^2$ and $\gamma$ is Euler's constant.
Indeed put $r=dm$. The series in $m$ for $W(dm)/W(d)$, with
denominator $m^{1+z'}$, is
\[
 \zeta(1+z')\prod_{p\nmid d}
     \left(1+(W(p)-1)p^{-1-z'}\right).
\]
At zero the product multiplied by $D(d)/d$ is $1/(\SSS\ph(d))$.
Its logarithmic derivative supplies the prime sums in
\eqref{centercoef}. More explicitly, convolve the product coefficients
with $\sum_{m\le y}1/m=\log y+\gamma+O(1/y)$, splitting at
$\sqrt{R/d}$ as in Lemma~\ref{mob}. The same absolute moment
bound applies, since at $p\nmid N$ the excess is $O(p^{-2+\sigma})$.

For $R\ge N^{w_0+\delta}$, multiply \eqref{centercoef} by
$\mu_I(d)$ and sum. The constant and $\log R$ terms disappear by
\eqref{coef}; $-\log d$ gives $1$ after normalization.
For the extra sum over $p\mid d$, write $d=pm$; the resulting
weight is $-\log p/(p-1)^3$ times the shifted sum over $(m,Np)=1$
in the proof of \eqref{overlap}. The same split at $N^{u/2}$
gives $\RR$. The error in \eqref{centercoef} sums to $\RR$ since
$\sum_{d\le N}D(d)/d\ll L$. Thus the sum for $\mu_I*\mathbf1$
\emph{including} $r=1$ is $1+\RR$, so
$\sum_{1<r\le R}c_I(r)W(r)/r=\RR$.

Choose $\delta>0$ small enough that $w_0+\delta+v<1$ and
$\delta<1/2$. Up to $N^{w_0+\delta}$ replace the prefix in
$b_*$ divided by $N$ by $N^{-1}\sum B(n)$; the cost in this
pairing is $O(L(N^{w_0+\delta}U+1)L^{O(1)}/N)$ since
$|c_I|\le\tau$ and $\sum_{r\le N}\tau(r)D(r)/r\ll L^{O(1)}$.
Above it, use partial summation and the bounded variation of the
normalized prefix from \eqref{mass}. This proves the second assertion.
\end{proof}

\section{The Gram kernel and localization}\label{sec:gram}

For $z\ge1$ put
$\Lambda_z(r)=\sum_{d\mid r,\,d\le z}\mu(d)\log(z/d)$.
For $r>1$ one has
\[
 c_I(r)=-\frac{\Lambda_{N^{w_0}}(r)-\Lambda_{N^u}(r)}{|I|L}.
\]
For $h\le1-v$ define $k_{I,h}(r)=c_I(r)\one_{r\le N^h}$.

\begin{lemma}\label{gram}
For fixed windows $I,J$ as in Lemma~\ref{trans}, uniformly in
$0<h,k\le1-v$,
\begin{equation}\label{gramf}
 \ip{k_{I,h}}{k_{J,k}}
   =\frac{1}{|I||J|}\int_{I\cap J}(\min(h,k)-x)_+\dx x
      +O\left(\frac{1}{|I||J|L}\right).
\end{equation}
For $I=[u,w_0]$ and $1/2+w_0\le h\le1-v$,
\begin{equation}\label{common}
 \ip{k_{I,h}}{Z}=E+o(1).
\end{equation}
\end{lemma}

\begin{proof}
By Graham's formula \cite{Graham}, in the form of
\cite[Lemma 1.6]{Sed}, for $1\le z,y\le m$ we have
\[
 \sum_{r\le m}\Lambda_z(r)\Lambda_y(r)=m\log\min(z,y)+O(m).
\]
For $2\le r\le m$, any cutoff larger than $m$ can first be
replaced by $m$, since $\Lambda_z(r)=\Lambda(r)$ for $z\ge r$.
Subtract the term at $1$ \emph{after} clipping both cutoffs; its
size is at most $\log^2 m$. Hence for $2\le R\le N$ the main term
on $1<r\le R$ is $R\log\min(z,y,R)$ with error $O(R)$.
If integer cutoffs are used, rounding the clipped positive-power
cutoffs changes each divisor sum by $O(\tau(r)/\lfloor z\rfloor)$
for the corresponding clipped $z$; Cauchy--Schwarz and
$\sum_{r\le R}\tau(r)^2\ll R(1+\log R)^3$ absorb the error
where the window sums are nonzero.

Difference twice in the logarithmic cutoffs. Since
$\min(u,w,y)=\int_0^y\one_{x\le u}\one_{x\le w}\dx x$ for
nonnegative arguments, this gives
\[
 \sum_{1<r\le R} c_I(r)c_J(r)
 =\frac{R}{|I||J|L}|I\cap J\cap[0,\lv R]|
   +O\left(\frac{R}{|I||J|L^2}\right).
\]
Below the larger lower cutoff the sum vanishes. With $q=\min(h,k)$,
partial summation with weight $1/r$ up to $N^q$ gives the main integral
\[
 \frac{1}{|I||J|}\int_0^q |I\cap J\cap[0,s]|\dx s .
\]
The endpoint term is $O(1/(|I||J|L))$, as is the integrated error,
uniformly since $q\le 1$. Interchanging the integrals proves \eqref{gramf}.

It remains to remove the logarithmic overshoot in
Lemma~\ref{trans}. Set $R_0=N^{1/2+w_0}$, $R_1=R_0 L^C$.
Use \eqref{gramf} at both $h=k=1/2+w_0$ and
$h=k=1/2+w_0+C\log L/L$; the latter is below $1-v$ for large $N$.
By subtraction, the squared norm of $c_I$ on $(R_0,R_1]$
is $O_I((1+\log L)/L)$. The squared norm of $Z$ there is
$O(1+\log L)$ by \eqref{shell}. Their pairing on any subinterval
is $O_I((1+\log L)/\sqrt L)=o(1)$. This proves \eqref{common}
without using \eqref{dist} at the exact square root.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:local}]
Divide $[a,b]$ into $m$ equal intervals $I_i$ of length
$\ell=(b-a)/m$ with upper endpoints $b_i$.
Let $k_i=k_{I_i,1/2+b_i}$ and
\[
 P_m=2\ell\sum_{i=1}^m k_i,\qquad K_b=2(b-a).
\]
Each $k_i$ uses only $N^a<r\le N^{1/2+b}$. For fixed $m$,
\eqref{gramf} gives $\norm{k_i}^2=(1+\ell)/(2\ell)+o(1)$
and cross terms $o(1)$. Meanwhile \eqref{common} gives a common
readout. Consequently
\begin{equation}\label{pm}
 \norm{P_m}^2=K_b(1+\ell)+o(1),\qquad
 \ip{P_m}{Z}=K_b E+o(1).
\end{equation}
Cauchy--Schwarz gives $\VV(a,1/2+b)\ge K_b E^2/(1+\ell)-o(1)$.
Since $E=O(1)$, taking $m$ arbitrarily large \emph{after} the
limit in $N$ proves \eqref{loc}. For the full range enlarge the
summation interval before taking $b\uparrow1/2-v$.
\end{proof}

\subsection*{The cost of a common upper cutoff}

We specify exactly what can be achieved by the preceding argument.
Fix $0<a<b<1/2-v$, let $d=b-a$ and $h_*=1/2+b$. Consider
\[
 T_N=\sum_{i=1}^n t_i k_{I_i,h_i}, \qquad
 I_i\subseteq [a,b],\quad |I_i|>0,\quad
 1/2+\sup I_i\le h_i\le h_* .
\]
The number of terms, intervals, exponents and real coefficients are
fixed independently of $N$. Overlap is allowed. Put
\[
 s(T)=\sum_i t_i,\qquad q(T)=\lim_{N\to\infty}\norm{T_N}^2 .
\]
By \eqref{gramf} the limit exists, and by \eqref{common},
$\ip{T_N}{Z}=s(T)E+o(1)$. For $q(T)>0$, Cauchy--Schwarz gives
the coefficient $s(T)^2/q(T)$ in a lower bound of the form
\eqref{loc}, since $E=O(1)$.

\begin{proposition}[Window tests]\label{prop:windows}
For the family just defined, the supremum of $s(T)^2/q(T)$ over
combinations with $q(T)>0$ is
\[
 \begin{cases}
  \log(1+2d), & \text{if every }h_i=h_*,\\
  2d,         & \text{if each }h_i\text{ may vary as above}.
 \end{cases}
\]
The single test $k_{[a,b],h_*}$ gives $2d/(1+d)$, strictly below
both suprema.
\end{proposition}

\begin{proof}
In $L^2(\mathbb R^2,\dx x\dx y)$ associate to each test the function
\[
 F_{I,h}(x,y)=|I|^{-1}\one_{\{x\in I,\ x<y\le h\}} .
\]
The overlap areas give exactly the limiting inner products in
\eqref{gramf}. Thus for $F=\sum_i t_i F_{I_i,h_i}$ we have
$q(T)=\norm{F}_2^2$. This realizes the Gram matrix of the tests
only; it makes no assumption about a limit of $Z$.

With a common upper cutoff, $F(x,y)=f(x)\one_{\{x<y\le h_*\}}$,
where $f=\sum_i t_i\one_{I_i}/|I_i|$. Hence
\[
 s(T)=\int_a^b f(x)\dx x,\qquad
 q(T)=\int_a^b(h_*-x)f(x)^2\dx x .
\]
Weighted Cauchy--Schwarz bounds the ratio by
$\int_a^b(h_*-x)^{-1}\dx x=\log(1+2d)$.
Step functions approximating $(h_*-x)^{-1}$ in $L^2([a,b])$
give ratios tending to this value, since $h_*-x$ is bounded above
and below by positive constants. The single full window has a
constant profile, so its ratio $2d/(1+d)$ is strictly smaller.

For varying cutoffs put
\[
 P(x,y)=2\one_{\{a<x<b,\ x<y\le x+1/2\}} .
\]
Every admissible $F_{I,h}$ satisfies $\int P F_{I,h}=1$, because
$h\ge x+1/2$ for $x\in I$. Consequently
\[
 s(T)^2=\left(\int P F\right)^2\le \norm{P}_2^2 q(T)=2d\,q(T).
\]
In particular a null combination has $s(T)=0$. The fixed partitions
in \eqref{pm} give ratios $2d/(1+d/m)$, approaching $2d$.
Finally $\log(1+2d)<2d$ for $d>0$.
\end{proof}

\section{Prime interchange and the two blocks}\label{sec:exchange}

On rows where $r$ and $s$ are prime, exchanging them leaves $B(N-rs)$
unchanged. For products near $N$ this exchange acts almost as reflection
about $1/2$ on the logarithmic scale. We use it to remove a component
of the test on $[a,v]$ without changing its asymptotic pairing
with $Z$. The remaining block has a different symmetry and benefits
from a different weight.

\begin{proof}[Proof of Theorem~\ref{thm:exchange}]
Put $B_0=1/2-v$. Let $g$ be a fixed bounded real-valued function on $[0,1]$,
Lipschitz on each of finitely many open subintervals of a partition,
with $g(1-y)=-g(y)$ and $g=0$ outside $(v,1-v)$. Put
\[
 H_g(r)=\one_{\{r\ {\rm prime}\}}(\lv r)g(\lv r),\qquad
 A_g=\int_v^{1/2}g(y)^2\dx y .
\]
The support lies in $N^a<r\le X$. Partial summation over primes gives
\[
 \norm{H_g}^2=\int_v^{1-v} y g(y)^2\dx y+o(1)=A_g+o(1).
\]
We first show
\begin{equation}\label{zero}
 \ip{H_g}{Z}=o(1).
\end{equation}
For the reference term, \eqref{mass} gives
$b_*(r)=W(r)(h(B)(1-r/X)+O(1/L))$.
On the prime support, $W(r)=1+O(N^{-v})$ except for $O_v(1)$
prime divisors of $N$. The factor $r/X$ costs $O(1/L)$ by prime
counting. The leading integral is $h(B)\int_v^{1-v}g(y)\dx y=0$.

For $Y$, omitting higher powers of $s$ costs $o(1)$ by the
prime-power estimate of Lemma~\ref{cap}. What remains is
\[
 \frac{1}{LN\SSS}
 \sum_{\substack{r,s>U\ {\rm prime}\\rs<N}}
 (\log r)(\log s)\,g(\lv r)\, B(N-rs).
\]
The sum with $B$ replaced by $|B|$ and $g$ by $1$ is $O(1)$:
on prime unit rows $D(r)\ll1$, so apply the pointwise bound in
Lemma~\ref{cap} and $\sum_{U<p\le X}1/p\ll_v1$; nonunit rows
are negligible. Interchange $r$ and $s$ and average.
For fixed $0<\e<v/2$, the part $rs\le N^{1-\e}$ is
$O(N^{-\e}L^{O(1)})$ by counting products with multiplicity.
Otherwise $|\lv r+\lv s-1|\le\e$. If $\lv r$ is farther than
$\e$ from each partition point, then
$g(\lv r)+g(\lv s)=g(\lv r)-g(1-\lv s)=O_g(\e)$.
The remaining strips contribute $O_{g,v}(\e)+o(1)$ by the same
row bound, since on a strip of width $2\e$ in $[v,1-v]$ the
prime harmonic mass is $O_v(\e)+o(1)$. Letting $\e$ decrease
after $N\to\infty$ proves \eqref{zero}.

For prime $r$, $c_I(r)=-|I|^{-1}\int_I\one_{x<\lv r}\dx x$.
Thus for $1/2+\sup I\le h\le1-v$,
\[
 \ip{k_{I,h}}{H_g}
 =-\frac{1}{|I|}\int_I\int_x^h g(y)\dx y\dx x+o(1).
\]
\medskip\noindent\textit{Two blocks of windows.}
Fix $v<b<B_0$. Write $P_L$ and $P_R$ for the construction $P_m$
in \eqref{pm} applied separately to $[a,v]$ and $[v,b]$, using $m$
equal cells in each block. Both are vectors on $N^a<r\le X$.
For fixed $b,m$ we have
\begin{equation}\label{blocks}
 \ip{P_L}{Z}=2\Delta E+o(1),\quad
 \ip{P_R}{Z}=2(b-v)E+o(1),\quad
 \ip{P_L}{P_R}=o(1).
\end{equation}
The last assertion follows from the disjoint interiors of the windows
in \eqref{gramf}, not from disjoint supports in $r$.

For a block $D=[u,w]$ and its corresponding test $P_D$, the preceding
formula for $\ip{k_{I,h}}{H_g}$ gives
\begin{equation}\label{cross}
 \lim_{m\to\infty}\lim_{N\to\infty}\ip{P_D}{H_g}
 =-2\int_u^w\int_x^{x+1/2}g(y)\dx y\dx x .
\end{equation}
Indeed, in each cell the upper limit initially uses the right
endpoint in place of $x$. The total error in replacing it by $x$
is at most $2\sup|g|\,(w-u)^2/m$.

For the right block, let $b\uparrow B_0$ in \eqref{cross}.
The resulting domain $v<x<B_0$, $x<y<x+1/2$ is invariant under
$(x,y)\mapsto(1/2-x,1-y)$. Its integral is zero by antisymmetry.
This cancellation need not hold at a fixed $b<B_0$.

For the left block define $F_L(y)$ to be the length of
$[a,v]\cap[y-1/2,y]$. By changing the order of integration and
reflecting the part above $1/2$, the right side of \eqref{cross} is
\[
 -2\int_v^{1/2}\bigl(F_L(y)-F_L(1-y)\bigr)g(y)\dx y .
\]
Here $F_L(y)=\Delta$ and $F_L(1-y)=(v-\max(a,1/2-y))_+$ for
$v<y<1/2$. We now choose $g$ to be their difference:
\[
 g(y)=
 \begin{cases}
   \Delta, & v<y\le B_0,\\
   1/2-a-y, & B_0<y<1/2-a,\\
   0, & 1/2-a\le y\le1/2 .
 \end{cases}
\]
Extend by antisymmetry and zero as above. The sloping part has
width $\Delta$, so $A_g=\Delta^2 j_0+\Delta^3/3=R/4$.
The left block therefore has limiting pairing $-2A_g$ with $H_g$.

\medskip\noindent\textit{Combining the tests.}
In the order $N\to\infty$, $m\to\infty$, $b\uparrow B_0$, the Gram
matrix of $(P_L,P_R,H_g)$ tends by \eqref{pm} and \eqref{cross} to
\[
 G=\begin{pmatrix}
  2\Delta & 0 & -2A_g\\
  0 & 2j_0 & 0\\
  -2A_g & 0 & A_g
 \end{pmatrix}.
\]
Thus adding $2H_g$ to $P_L$ reduces its limiting squared norm to
$2\Delta-R$, without affecting the limiting cross term with $P_R$.
This quantity is positive since $R/(2\Delta)=2\Delta(j_0+\Delta/3)<1$.
Weight the corrected block by its signal coefficient divided by its
limiting squared norm. Explicitly, take
\begin{equation}\label{split}
 \alpha=\frac{2\Delta}{2\Delta-R},\qquad
 T=\alpha(P_L+2H_g)+P_R .
\end{equation}
Equations \eqref{zero} and \eqref{blocks} give, for fixed $m,b$,
\[
 \ip{T}{Z}=s_b E+o(1),\qquad s_b=2\alpha\Delta+2(b-v).
\]
In the stated order of limits,
\[
 \norm{T}^2\ \longrightarrow\ \alpha^2(2\Delta-R)+2j_0
 =K_{\rm split},\qquad s_b\ \longrightarrow\ K_{\rm split}.
\]
For $b$ close enough to $B_0$ and then $m$ large enough, the actual
squared norm is bounded away from zero for all sufficiently large $N$.
Apply Cauchy--Schwarz once on the common row range and divide first:
\[
 \VV(a,1-v)\ge \frac{s_b^2}{\norm{T}^2}|E|^2-o(1).
\]
The coefficient can be made arbitrarily close to $K_{\rm split}$
by these choices. Since $E=O(1)$, this proves \eqref{better} without
multiplying an error term by a possibly unbounded sum of squares.
\end{proof}

\paragraph{Why split the interval?}
If the two blocks are first added with equal weights, the test
$P_L+P_R+2H_g$ gives only $K_0^2/(K_0-R)$. The gain from
\eqref{split} is strictly positive:
\[
 K_{\rm split}-\frac{K_0^2}{K_0-R}
   =\frac{2j_0 R^2}{(2\Delta-R)(K_0-R)}>0.
\]
For $a=1/25$ and $v=2/25$, the following coefficients all apply to
the same sum $\VV(0.04,0.92)$, enlarging the row range before
taking $b\uparrow 0.42$ when needed.
\begin{center}
\renewcommand{\arraystretch}{1.45}
\setlength{\tabcolsep}{10pt}
\begin{tabular}{@{}lcr@{}}
\hline
Test & Coefficient of $|E|^2$ & Approximation\\
\hline
Single full window & $\displaystyle\frac{38}{69}$ & $0.550725$\\[4pt]
Common cutoff, optimized & $\log(44/25)$ & $0.565314$\\
Window-dependent cutoffs & $\displaystyle\frac{19}{25}$ & $0.760000$\\[5pt]
Prime interchange, equal weights & $\displaystyle\frac{27075}{35519}$ & $0.762268$\\[5pt]
Prime interchange, split weights & $\displaystyle\frac{17362}{22775}$ & $0.762327$\\[4pt]
\hline
\end{tabular}
\end{center}

\section{What the inequality leaves open}

In the example with $v=2/25$, the sufficient condition
$\VV(0.04,0.66)\le 0.006144+o(1)$ would imply
$|E|\le0.16+o(1)$ by \eqref{loc}. The number $0.16$ merely
illustrates the scaling. We have not proved that variance estimate.
Lemma~\ref{cap} gives only $O(L)$ on a fixed positive range of
exponents.

To see what is missing, for $\mathcal D\subseteq\{r:1<r\le X\}$ the
uncentered second moment is exactly
\[
 \sum_{r\in\mathcal D}\frac{Y(r)^2}r
 =\frac{1}{N^2\SSS^2}
 \sum_{r\in\mathcal D}r
 \sum_{U<s_1,s_2<N/r}
 \Lambda(s_1)\Lambda(s_2)B(N-rs_1)B(N-rs_2).
\]
The diagonal costs $O(L^4N^{-v})$ on the full range. The
off-diagonal terms must be compared with the two centering terms
$-2\ip{Y}{b_*}+\norm{b_*}^2$, with the inner product restricted
to $\mathcal D$. Both arguments of $B$ share the \emph{same}
cofactor $r$; for a mixture of two- and three-factor weights the
cross term is essential. The projection bounds do not supply this
comparison. A one-sided estimate for a signed projection could
also suffice in applications where large negative discrepancies
are harmless.

\paragraph{Use of AI and human understanding.}
The text was generated primarily by AI systems, which also contributed
substantially to the mathematical arguments. The author reports
understanding some parts of the arguments. AI-assisted checks included
attempts to find counterexamples, verification of algebraic identities
and comparison with prior work. These checks are not a substitute for
independent mathematical review.

\bigskip
\noindent\rule{\linewidth}{0.4pt}\par
\begingroup\small
\noindent\textit{2020 Mathematics Subject Classification.}
Primary 11N36; Secondary 11P32.\par
\smallskip
\noindent\textit{Keywords.} Sieve methods, almost primes, Vaughan's identity,
mean square estimates, Goldbach-type problems.\par
\smallskip
\noindent Copyright 2026 yong Li. This work is licensed under the
\href{https://creativecommons.org/licenses/by/4.0/}{Creative Commons
Attribution 4.0 International License (CC BY 4.0)}.\par
\endgroup

\end{document}